\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=27mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prime-power congruences for weighted harmonic sums},pdfauthor={Mingon Kim}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vp}{v_p}
\DeclareMathOperator{\lcm}{lcm}
\title[Prime-power congruences for weighted harmonic sums]{Prime-power congruences for weighted harmonic sums}
\author{Mingon Kim}
\address{Independent researcher, Busan, Republic of Korea}
\email{nut40000000@gmail.com}
\urladdr{https://orcid.org/0009-0004-3573-9929}
\date{December 3, 2026}
\subjclass[2020]{Primary 11S05; Secondary 11A07, 11Y16}
\keywords{Weighted harmonic sums, truncated logarithms, $p$-adic zeros, congruences modulo prime powers}
\begin{document}
\begin{abstract}
Let $G_n(x)=\sum_{j=1}^n x^j/j$. For $p\ge5$ an isometric change of variable on each entire unit residue disk over $\Q_p$ puts $G_n$ into linear or quadratic form. The exponent and leading coefficient are explicit, even when $p\mid n$. In particular, $G_n$ has at most $p+\gcd(n,p-1)-2$ distinct unit zeros. The same forms count the solutions at each finite precision. A Taylor transfer computes Rogers's sets $J_{p^s}(x)$ at arbitrary unit inputs once the associated base tree is finite. Two exact computations classify all inputs for $p=2,3,5,7$. For $p=7$ the numbers of index--input pairs are $94$, $67$ and $74$ at precisions $s=1$, $s=2$ and every $s\ge3$, respectively.
\end{abstract}
\maketitle
\begin{center}\footnotesize Independent researcher, Busan, Republic of Korea\\
\href{mailto:nut40000000@gmail.com}{nut40000000@gmail.com}\enspace$\cdot$\enspace
\href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}\end{center}
\smallskip
\noindent\textbf{R\'esum\'e.}
Pour $p\ge5$, un changement de variable isom\'etrique ram\`ene le logarithme tronqu\'e $G_n$ \`a une forme lin\'eaire ou quadratique sur chaque disque r\'esiduel de $\Z_p^\times$. On en d\'eduit une borne uniforme pour le nombre de z\'eros et une formule pour le nombre de solutions modulo $p^s$. On calcule les ensembles de Rogers pour tout argument inversible lorsque l'arbre modulo $p$ est fini. Les calculs sont exhaustifs pour $p=2,3,5,7$.

\section{The prime-power question}
For a prime $p$ normalize $\vp(p)=1$ and put $\vp(0)=+\infty$. For $x\in\Z_p^\times$ write
\[
 G_n(x)=\sum_{j=1}^{n}\frac{x^j}{j},\qquad
 J_{p^s}(x)=\{n\ge1:G_n(x)\in p^s\Z_p\}.
\]
Boyd studied the tree of indices for the ordinary harmonic sums $G_n(1)$ \cite{Boyd}. Rogers extended the tree to unit inputs and asked how to determine $J_{p^s}(x)$ when $s>1$ and $x$ is incongruent to every $p$th power modulo $p^s$ \cite[p.~14]{Rogers}. The distinction already appears for $p=5$ and $x=2$. The fifth powers among units modulo $25$ are $1,7,18,24$.

There are two variables in this problem. With $n$ fixed, Theorem~\ref{thm:disk} describes all inputs in a residue disk simultaneously. With the input fixed, Proposition~\ref{prop:transfer} reduces membership at higher precision to an explicit finite calculation for each index in the base tree. The enumeration terminates whenever that tree is finite. Its finiteness for every prime and unit is Rogers's separate Conjecture~1. For $x=1$, Carofiglio, Cherubini and Gambini proved finiteness for $p\le16843$ with the possible exception of $1381$ \cite{CCG}. The contribution here concerns the variation of the input and higher precision.

\section{A normal form on the whole unit disk}
Write $\omega$ for the Teichm\"uller representative of a nonzero residue modulo $p$, so that $\omega^{p-1}=1$. Set $D_n(X)=G'_n(X)=1+X+\cdots+X^{n-1}$. For $h\in p\Z_p$ the variable $x=\omega+h$ ranges over the entire residue disk. An isometry below preserves the valuation of every difference.

\begin{theorem}\label{thm:disk}
Let $p\ge5$ and $n\ge1$. In each row of Table~\ref{tab:disk} there is a bijective isometry $\Phi:p\Z_p\to p\Z_p$ fixing $0$ such that
\begin{equation}\label{eq:form}
 G_n(\omega+h)=G_n(\omega)+B\,\Phi(h)^e \qquad(h\in p\Z_p).
\end{equation}
\end{theorem}
\begin{table}[ht]
\caption{Exponent and coefficient at the representative $\omega$.}\label{tab:disk}
\centering
\begin{tabular}{lcc}\toprule
Condition & $e$ & $B$\\\midrule
$\omega=1$ & $1$ & $n$\\
$\omega\ne1,\ \omega^n\ne1$ & $1$ & $(\omega^n-1)/(\omega-1)$\\
$\omega\ne1,\ \omega^n=1$ & $2$ & $n/(2\omega(\omega-1))$\\\bottomrule
\end{tabular}
\end{table}

The local quadratic change of variable is the one-dimensional construction underlying the $p$-adic Morse lemma \cite[Lemma~3.3]{CH}. Here $n$ may be divisible by an arbitrary power of $p$. The estimates below establish the normalized change of variable on the same disk $p\Z_p$ for every $n$.

\begin{proof}
A restricted series $R\in\Z_p\langle z\rangle$ has coefficients tending to zero and is $1$-Lipschitz on $\Z_p$. Hence $z\mapsto z+pR(z)$ is an isometry onto $\Z_p$. Indeed, for each target $w$ the map $z\mapsto w-pR(z)$ is a strict contraction. We apply this observation after writing $h=pz$.

At $\omega=1$, expand $D_n(1+h)=((1+h)^n-1)/h$ and integrate to obtain
\[
\frac{G_n(1+pz)-G_n(1)}{np}
=z+\sum_{i=2}^n\binom{n-1}{i-1}\frac{p^{i-1}}{i^2}z^i.
\]
For $i\ge2$ we have $i-1-2\vp(i)\ge1$, since $\vp(i)\le(i-1)/(p-1)$ and the left side is an integer. The right side is $z+pR(z)$ and fixes zero.

For any $a\in\Z_p$ let $d_j=[T^j]D_n(a+T)\in\Z_p$. Exact integration gives
\begin{equation}\label{eq:taylor}
G_n(a+h)-G_n(a)=\sum_{i=1}^n d_{i-1}h^i/i.
\end{equation}
If $\omega\ne1$ and $\omega^n\ne1$, the derivative $D_n(\omega)$ is a unit because reduction is injective on the $(p-1)$st roots of unity. Divide \eqref{eq:taylor} by $pD_n(\omega)$ at $a=\omega$ and $h=pz$. The linear coefficient is one. Every coefficient with $i\ge2$ has valuation at least $i-1-\vp(i)\ge1$.

Suppose finally that $\omega\ne1$ and $\omega^n=1$. Then
\[
\frac{D_n(\omega+h)}n
=\frac{1}{\omega-1+h}\sum_{t=1}^n
    \frac{1}{t}\binom{n-1}{t-1}\omega^{-t}h^t.
\]
The coefficient of $h$ is $1/(\omega(\omega-1))$. For $j\ge1$ the coefficient of $h^j$ has valuation at least $-\lfloor\log_p j\rfloor$, since $(\omega-1+h)^{-1}\in\Z_p[[h]]$. Integration and normalization by $Bp^2z^2$ give a series with constant term one. The coefficient of $z^{j-1}$, $j\ge2$, has valuation at least
\[
j-1-\lfloor\log_p j\rfloor-\vp(j+1)\ge1.
\]
For $j=2$ this follows directly. For $j\ge3$ the two subtracted terms sum to at most $(2j-1)/(p-1)$, giving a positive lower bound tending to infinity. Thus the normalized series is $1+pR(z)$. Its binomial square root is $1+pS(z)$ with $S\in\Z_p\langle z\rangle$, since $\binom{1/2}{k}\in\Z_p$ for odd $p$. Now take $\Phi(pz)=pz(1+pS(z))$. In the two linear cases use $p$ times the corresponding normalized map. Each map is a bijective isometry with the asserted identity.
\end{proof}

\begin{lemma}\label{lem:center}
For every complex root of unity $\zeta$, $G_n(\zeta)\ne0$. For $\omega\in\Z_p^\times$ of order $m\mid p-1$, put $L=\lcm(1,\ldots,n)$ and $H_n=G_n(1)$. Then
\[
 \vp(G_n(\omega))\le
 \left\lfloor\log_p\!\left((LH_n)^{\varphi(m)}\right)\right\rfloor
 -\lfloor\log_p n\rfloor .
\]
\end{lemma}
\begin{proof}
At $1$ the claim follows from $H_n>0$. At any other root of unity, a zero would give
\[
 1=\sum_{j=1}^{n-1}\frac{\zeta^j}{j(j+1)}+\frac{\zeta^n}{n},
\]
by expanding $(1-\zeta)G_n(\zeta)/\zeta$. All weights are positive and sum to one. Equality of real parts forces every power occurring with positive weight to equal one, including $\zeta$.
Take a primitive $m$th root $\zeta$. The nonzero integer norm of $LG_n(\zeta)$ has absolute value at most $(LH_n)^{\varphi(m)}$. All conjugate factors are $p$-integral and one is $LG_n(\omega)$, since $p$ splits completely in $\Q(\zeta)$. Subtracting $\vp(L)=\lfloor\log_p n\rfloor$ proves the bound.
\end{proof}

\begin{corollary}\label{cor:zeros}
The number of distinct zeros of $G_n$ in $\Z_p^\times$ is at most $p+\gcd(n,p-1)-2$ for $p\ge5$.
\end{corollary}
\begin{proof}
Put $C=G_n(\omega)$. A linear disk contains a zero precisely when $-C/B\in p\Z_p$, and then it contains one. A quadratic disk contains two zeros precisely when $-C/B$ is the square of a nonzero member of $p\Z_p$, and otherwise contains none, since $C\ne0$ by Lemma~\ref{lem:center}. There are $g-1$ quadratic disks and $p-g$ linear disks, with $g=\gcd(n,p-1)$.
\end{proof}

\begin{corollary}\label{cor:counts}
Write $C=G_n(\omega)$ and $d=\vp(B)$. For $s\le d+e$ the number of solutions $x\bmod p^s$ in the disk is $p^{s-1}$ if $\vp(C)\ge s$ and zero otherwise. For $s>d+e$ it is zero unless $\vp(C)\ge d+e$. Under this last condition put $m=s-d-e$ and $u=-C/(Bp^e)$. The number is
\[
p^{d+e-1}\,\#\{z\bmod p^m:z^e\equiv u\bmod p^m\}.
\]
\end{corollary}
\begin{proof}
The substitution $\Phi(h)=pz$ induces a bijection at every precision, and $z$ ranges over all residues modulo $p^{s-1}$. Reducing \eqref{eq:form} gives the formula. For $e=2$ the last factor is $p^{\lfloor m/2\rfloor}$ if $u\equiv0\bmod p^m$. Otherwise it is $2p^b$ if $\vp(u)=2b$ and the unit part is a square modulo $p$, and zero in the remaining cases.
\end{proof}

\section{Changing the input and exhausting the index tree}
\begin{proposition}\label{prop:transfer}
Let $p$ be any prime and $x,a\in\Z_p^\times$ with $x\equiv a\bmod p$. At precision $p^s$, \eqref{eq:taylor} with $h=x-a$ needs only the terms $1\le i\le\min(n,2s-1)$. If the base set $J_p(a)$ is finite, then $J_{p^s}(x)$ can be enumerated completely for each such input.
\end{proposition}
\begin{proof}
For $h\in p^l\Z_p$ with $l\ge1$ every term on the right of \eqref{eq:taylor} belongs to $p^l\Z_p$. This recovers Rogers's congruence preservation \cite[Prop.~2.2]{Rogers}. For $i\ge2s$, $i-\vp(i)\ge i/2\ge s$, proving the truncation. The few required $d_j$ follow from $(1-X)D_n(X)=1-X^n$ at a center with $1-a$ a unit, and from $d_{i-1}=\binom ni$ at $a=1$.

For $0\le r<p$ split off the $p$-divisible denominators to get
\begin{equation}\label{eq:split}
G_{pm+r}(x)=p^{-1}G_m(x^p)+
 \sum_{\substack{1\le j\le pm+r\\p\nmid j}}\frac{x^j}{j},
 \qquad G_0(x)=0.
\end{equation}
The last sum is integral and $x^p\equiv x\bmod p$. It follows that a positive child $pm+r\in J_p(x)$ has $m=0$ or $m\in J_p(x)$. Enumerate from zero, checking all positive children of each surviving parent. An empty generation certifies exhaustion. Test the resulting indices by \eqref{eq:taylor}, with the anchor values evaluated as below. This gives the entire set because $J_{p^s}(x)\subseteq J_p(a)$.
\end{proof}

For the small primes it is useful to stop lifting all residues once their neighborhoods have separated. Suppose $p$ is odd, $\vp(G_n(x_0))\ge s$, and $d=\vp(D_n(x_0))$ satisfies $2d<s$. Put $l=s-d$. On $x_0+p^l\Z_p$, substitution of $h=p^lz$ into \eqref{eq:taylor} and division by $p^{l+d}$ give an integral constant, a unit linear coefficient, and higher coefficients divisible by $p$. Indeed $(i-1)l-\vp(i)-d\ge1$ for $i\ge2$. The contraction argument in Theorem~\ref{thm:disk} shows that the disk contains one $p$-adic zero. At each precision $t\ge s$ it accounts for exactly $p^d$ residues modulo $p^t$.

\section{Complete small-prime computations}
Let $N_p(s)$ count the pairs $(n,\bar x)$ with $\bar x\in(\Z/p^s\Z)^\times$ and $n\in J_{p^s}(\bar x)$. The certificates described in Section~\ref{sec:verification} give the following values.
\begin{center}
\begin{tabular}{crrr}\toprule
$p$ & $N_p(1)$ & $N_p(2)$ & $N_p(s)$ for every $s\ge3$\\\midrule
2&0&0&0\\
3&3&3&3\\
5&45&36&36\\
7&94&67&74\\\bottomrule
\end{tabular}
\end{center}
For $p=2$, the unique denominator with greatest $2$-adic valuation is $2^{\lfloor\log_2 n\rfloor}$. Thus $\vp(G_n(x))=-\lfloor\log_2 n\rfloor$ for a unit input. At $p=3$ the base sets are $\{2,7,22\}$ in residue $1$ and empty in residue $2$. The three surviving derivatives are units.

For $p=5$ the base counts in increasing order of unit residues are $3,37,4,1$, as in Rogers's Table~1. Of the 45 pairs, 36 have unit derivative and the other 9 have no lift to modulus 25. In particular,
\[
\begin{aligned}
J_{25}(2)&=\{97,1560537,7802685,195067126\},\\
J_{125}(2)&=J_{625}(2)=\{1560537\},\qquad J_{3125}(2)=\varnothing .
\end{aligned}
\]
The last index has $G_{1560537}(2)\equiv2500\bmod3125$. In the printed example for $J_{25}(7)$ in \cite[p.~14]{Rogers}, the entry $499$ should read $99$. In fact $G_{99}(7)\equiv0$ and $G_{499}(7)\equiv5\bmod25$. The complete set is $\{3,19,99,2486,12431,312107\}$. The entry $J_{125}(32)=\varnothing$ on the same page is recovered.

For $p=7$ the base counts are $13,0,4,0,12,65$. Sixty pairs have unit derivative. The only other surviving base pair modulo $49$ has $n=30$, $x\equiv6\bmod7$. Direct rational evaluation of $G_{30}(6)/49$, $D_{30}(6)/7$ and $D'_{30}(6)/2$ gives residues $3,1,4$ modulo $7$. Equation~\eqref{eq:taylor} then yields
\[
G_{30}(6+7t)/49\equiv 3+t+4t^2=4(t-2)(t-3)\pmod7.
\]
Thus all seven lifts survive modulo 49, while beyond that level there are two disks, $x\equiv20,27\bmod49$. Both have derivative valuation one. The lifting argument of Section~3 gives $60+2\cdot7=74$ at every subsequent precision.

There is also an omitted row in Rogers's Table~2. Among odd primes below $550$, the first generation $1\le n<p$ is nonempty at $x=2$ for 61 primes. The 60 primes in the printed table omit $421$. All generations of its base tree are
\[
\{22,402\},\quad\{9346,169324,169499\},\quad
\{3934996,71285783,71359431\},\quad\varnothing .
\]
Each derivative is a unit in the disk $x\equiv2\bmod421$, and $J_{421^2}(2)$ at the fixed integer input is empty.

\section{Verification and reproducibility}\label{sec:verification}
Both evaluators retain the loss of precision from every denominator. For $b=\lfloor\log_p n\rfloor$, the first computes $p^bG_n(x)$ modulo $p^{s+b}$, splitting by $\vp(j)$ as in \eqref{eq:split}. For $p\nmid i$, the coefficient of $\binom{k}{h}$ in the Newton expansion of $k\mapsto(i+pk)^{-1}$ is
\[
  \frac{(-p)^h h!}{i(i+p)\cdots(i+hp)}.
\]
This follows by induction on the forward difference. At precision $p^t$ all $h\ge t$ vanish. To sum the remaining weighted coefficients over $k<q$, extract the coefficient of $T^h$ in $\sum_{k<q}(b_0(1+T))^k$, where $b_0$ is the weight between adjacent terms in the residue class. Binary splitting gives the truncated polynomial without iterating to~$q$.

The second evaluator uses blocks of length $M=p(p-1)$. On an index $i+Mk$ with $p\nmid i$, expand $x^{Mk}=(1+(x^M-1))^k$ by the binomial theorem and $(i+Mk)^{-1}$ by the finite geometric expansion modulo $p^t$. Terms of total order at least $t$ vanish. Hence the unit contribution of each full block agrees modulo $p^t$ with an integer-valued polynomial in $k$ of degree at most $t-1$ over $\Z_p$. Its prefix sum has degree at most $t$ and can be interpolated from the first $t+1$ prefixes in the binomial basis. The final partial block is summed directly. This evaluator reconstructs every base generation, every higher-precision survivor and each final derivative valuation independently of the Taylor-transfer implementation. For the $421$ tree, a separate computation at a Teichm\"uller center is checked by enumerating every child at $x=2$.

The supplement contains the exact programs, the three complete small-prime certificates, the additional $421$ certificate and the verification log. The independent checker examines $31,646,1821$ candidates for $p=3,5,7$, respectively, and makes $3196$ comparisons against direct rational sums. Separate checks compare full value distributions on $240$ disks ($33296$ inputs). The Lean~4.19.0 file checks the two rational residues at $99,499$ and the seven rational evaluations in the $p=7$ example. The general results use the proofs given above.

\section*{Research provenance and use of artificial intelligence}
Mingon Kim set the research direction, requesting a problem amenable to a local--global divisibility argument. OpenAI Codex selected Rogers's problem, developed the proofs and computations, wrote the verification programs and the Lean file, searched the literature, and drafted the text throughout, including the abstracts, references and this disclosure. The norm estimate was motivated by the use of a complex size bound alongside local divisibility in Rubinstein's outline \cite{Rubinstein}. Its proof here uses the elementary algebraic norm. The named human contributor is the corresponding author.

\end{document}